\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{mathpazo,amssymb,mathtools,microtype}
\usepackage[a4paper,textwidth=155mm,textheight=234mm,centering,headheight=15pt,headsep=7mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{154960}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered=true,
 pdftitle={Elementary proofs of modularity at conductors 32 and 42},
 pdfsubject={Theta duplication, a quartic differential equation and the point counts of elliptic curves}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}

\newcommand{\Hh}{\mathfrak H}
\newcommand{\dd}{\mathrm d}

\newcommand{\rad}{\operatorname{rad}}
\newcommand{\SL}{\mathrm{SL}_2(\Z)}
\newcommand{\Gam}{\Gamma_0}
\newcommand{\mat}[4]{\begin{pmatrix}#1&#2\\#3&#4\end{pmatrix}}
\newcommand{\sm}[4]{\left(\begin{smallmatrix}#1&#2\\#3&#4\end{smallmatrix}\right)}

\newcommand{\ve}{\varepsilon}
\title[Elementary proofs of modularity at conductors 32 and 42]{Elementary proofs of modularity\\ at conductors 32 and 42}
\subjclass[2020]{Primary 11G05, 11F20\quad Secondary 11F11, 11F27}
\keywords{Elliptic curves, modularity, theta functions, eta quotients, Frey curves}
\author[M. Davidson]{Morley Davidson}
\address{Department of Mathematical Sciences, Kent State University, Kent, OH 44242, USA}
\date{28 December 2026}
\hypersetup{pdfauthor={Morley Davidson}}

\makeatletter
\let\manuscriptdate\@date
\let\@date\@empty
\renewcommand{\@setauthors}{%
  \begingroup
  \centering
  {\large\scshape\authors\par}
  \vskip 4pt
  {\small\manuscriptdate\par}
  \endgroup
  \vskip 12pt}
\makeatother
\begin{document}
\begin{abstract}
We give elementary proofs of modularity for the curves $y^2=x^3-x$
and $y^2=x(x+1)(x+64)$, of conductors $32$ and $42$, respectively.
In each case a differential identifies a Fourier coefficient with
the trace modulo a prime, and a separate parity argument yields
equality over the integers. At conductor $32$ we obtain the
differential by differentiating a theta duplication formula.
At conductor $42$ we identify the quotient of a logarithmic
derivative by a known newform and deduce a quartic differential
equation from an identity of Raghava. Symmetry at the eight cusps
reduces the Fourier calculations at this level to degree seven.
We prove the transformation laws, newness and the full Euler
products, and explain the obstruction to using a single eta
quotient for a Frey curve.
\end{abstract}
\maketitle

\section{Introduction}

The question behind this paper came up in conversation with someone
who is not a mathematician. I had been showing them Euler's pentagonal
number expansion
\[
    (1-q)(1-q^2)(1-q^3)\cdots
             =1-q-q^2+q^5+q^7-q^{12}-q^{15}+\cdots
\]
and explaining the multiplicativity of Ramanujan's tau function.
I thought of Edward Frenkel's \emph{Love and Math} \cite{Frenkel}
and his wish to share the mysteries of mathematics.
Remembering the example of conductor eleven, I showed them his
Numberphile video on the Langlands program \cite{Numberphile}.
To see the attraction of this example, one need only multiply
out a few terms of the product
\[
       q\prod_{n\ge1}(1-q^n)^2(1-q^{11n})^2 .
\]
Subtracting the coefficient of $q^p$ from the prime $p$ gives the
number of solutions of $y^2+y=x^3-x^2$ modulo $p$.

As soon as we finished watching, it occurred to me to ask AI
for help in finding elementary proofs.
Could we start with the products themselves and get all the way
to the arithmetic of their coefficients?
I first worked out the method with ChatGPT for the curve of
conductor $11$ and then applied it at conductor $32$.
We came to the argument independently of Andrew Granville's work.
It was a pleasure to find the very same weighted sum of two squares
in Andrew's Montr\'eal lectures \cite{Granville}, where he had already
carried the calculation at conductor $32$ all the way to the Euler product.
Section~\ref{history} describes what the two arguments
share and where they differ.

\subsection{The first example}
Consider the classical congruent number curve $E$ given over $\Q$
by $y^2=x^3-x$.
For $\tau$ in the upper half-plane $\Hh$ put $q=e^{2\pi i\tau}$,
$P(q)=\prod_{n\ge1}(1-q^n)$, and $\eta(\tau)=e^{\pi i\tau/12}P(q)$.
The eta product associated with this curve has the expansion
\begin{equation}\label{product}
 f(\tau)=\eta(4\tau)^2\eta(8\tau)^2
   =qP(q^4)^2P(q^8)^2
   =\sum_{n\ge1}b(n)q^n=q-2q^5-3q^9+6q^{13}+\cdots .
\end{equation}
For each odd prime $p$ define
\[
 t_p=p-\#\{(x,y)\in\F_p^2:y^2=x^3-x\}=p+1-\#E(\F_p),
\]
where the projective count includes the unique point at infinity.

\begin{theorem}\label{main}
The series in \eqref{product} is the unique normalized weight-two newform
of trivial character on $\Gam(32)$, and $b(p)=t_p$ for every odd prime.
The curve has conductor $32$ and its full Hasse--Weil series satisfies
\begin{equation}\label{euler}
 L(E,s)=\prod_{p\ {\rm odd\ prime}}
    (1-t_pp^{-s}+p^{1-2s})^{-1}
   =\sum_{n\ge1}\frac{b(n)}{n^s}=L(f,s).
\end{equation}
The local factor at two is one, and both expansions converge
absolutely for $\Re s>3/2$.
\end{theorem}

We use the $L$-series formulation of modularity, in which the
Dirichlet coefficients of the curve give a modular form
\cite[Definition~24.32]{Sutherland}.
We prove the stronger assertion specifying the newform and the
exact level, and exhibit modular functions satisfying the equation of $E$.
The analytic ingredients are elementary calculus and convergent power
series, including a Gaussian summation formula proved below.
In Section~\ref{local} we compute the conductor from the minimal
discriminant and the components of the special fiber, explaining
the geometric definition in the course of the calculation.
The proof of the newform assertion and of~\eqref{euler} is independent
of any comparison between definitions of the conductor.

\subsection{Two ways of determining a trace}
For the curve of conductor $32$, the weighted sum of two squares
giving $b(p)$ has at most two terms, whereas the point count
involves $p$ abscissas. To compare them we pass through the single
coefficient
\[
                  [T^{p-1}](1-T^4)^{(p-1)/2}.
\]
The curve gives this coefficient by an elementary finite-field
calculation, and the product gives it by a change of variable
in a differential.
Differentiating a duplication formula yields a quotient unchanged
by $q\mapsto q^2$, and the constant term then determines the quotient.
The same variable will give the two coordinates of the modular
parametrization in Section~\ref{map}.

At conductor $42$ the form $g$ in Theorem~\ref{fortytwo} is a
difference of eta quotients. The problem is to find a function
$Z=q^{-1}+O(q)$ for which the replacement for the duplication
identity is
\[
             (DZ)^2=g^2(Z-4)(Z-1)(Z^2+3Z+4),
             \qquad D=q\,\frac{\dd}{\dd q}.
\]
Here two changes of variable over a finite field bring us from the
quartic to the curve $y^2=x(x+1)(x+64)$. This particular cubic has
three distinct roots modulo every good prime, so the trace is even
and its absolute value is at most $p-3$. On the modular side,
a representation by $b^2+7c^2$ supplies parity independently,
and a maximum argument gives the bound $p+1$. The difference is
now divisible by $2p$ and has absolute value at most $2p-2$.

The proof at conductor $32$ occupies Sections~\ref{theta}--\ref{local}
and can be read independently of the rest of the paper. Section~\ref{frey} explains both the attraction of split
cubics for this method and the obstruction to a single eta quotient
at the squarefree levels of interest. Sections~\ref{pilot}--\ref{analytic42}
develop the second example, including the verification of the quartic
identity and the comparison at the bad primes.

\subsection{Granville's calculation and the earlier literature}\label{history}
For the congruent number curves $y^2=x^3-n^2x$, Koblitz
\cite[Chapter~II, \S\S2 and~5]{Koblitz} develops the character sums
and the Gaussian-integer description of the $L$-series.
He discusses the level-$32$ cusp form for $n=1$ using Weil's
converse theorem in Chapter~III, \S3, equation~(3.40).
Martin and Ono \cite[Theorems~1--3]{MartinOno} list the eta-quotient
newforms of weight two, give corresponding curves and evaluate the
prime coefficients for the cases with complex multiplication.
The curve $E$ and the product \eqref{product} appear together in
Zudilin's lectures \cite[slides~8--9]{Zudilin}.

The closest precedent at conductor $32$ is Granville's 2011 course
\cite[Proposition~9.3 and \S10.6]{Granville}, where he considers
the very same curve $y^2=x^3-x$ and the product \eqref{product}.
He determines the trace by a second moment of character sums
and a congruence modulo eight. His equation~(10.3) is the weighted
sum of two squares in \eqref{binary} below, and he derives
multiplicativity, the prime-power formulas and the Euler product.
For the sign we follow his equation~(10.3) and the conclusion of
\S10.6, as one can check at $p=5$, where the seven affine points
give $b(5)=-2$. In \S15.11 he identifies the resulting function
as a weight-two cuspidal eigenform of level $32$.

Our argument shares Granville's arithmetic expansion and factorization
in $\Z[i]$, but we determine the trace by reducing a differential
modulo $p$ and then using parity. We also give a direct verification of the transformation law and the order at each cusp, and then establish newness. Lee \cite{Lee} treats $y^2=x^3+4x$ using Jacobsthal sums
and Newman's eta-quotient criterion. The elementary identity
\eqref{twocubic} with $\alpha=0$, $\beta=-1$ equates the two
curves' point counts at every odd prime. Even the binomial
congruence we recover is a theorem of Gauss
\cite[Theorem~1]{Cosgrave}, discussed in connection with these
traces by Walsh \cite[pp.~185--187]{Walsh}.

The relation between an invariant differential and the local
zeta function has a much wider history. Honda \cite{Honda}
develops it using formal groups, and Sadek
\cite[Corollary~2.1(a)]{Sadek} gives the congruence modulo $p$
for coefficients in a local parameter. For the present application we prove directly the short
change-of-parameter formula that will allow us to work in $q$.
Differential equations have also been used to construct explicit
modular parametrizations of elliptic curves. For example,
Kaneko and Sakai \cite{KanekoSakai} derive differential equations for
weight-four Eisenstein series, obtaining curves associated with the
eta quotients of Martin and Ono.

\subsection{What is already known at conductor 42}
Alaca, Alaca and Aygin \cite[Tables~3 and~4]{Alaca} give both the
curve $E_0$ in \eqref{secondcurve} and the exact difference of eta
quotients in \eqref{form42}. Their Theorem~4 and Corollary~1 give
point-count identities and divisibility by eight for this curve.
Their proof uses the modularity theorem to pass from the newform to
the point count. Here we take their explicit series as the starting
point and establish the correspondence with the two cubics directly.
The divisibility of a point count could not by itself justify
the independent parity assertion needed on the Fourier side.

A second precedent came to light while checking the differential.
The function $j$ in \eqref{monster} is the familiar series of
class $42\mathrm{A}$ in monstrous moonshine, whose expression in
terms of eta functions was recorded by Greubel in \cite{OEIS}. Raghava
\cite[Theorem~7.1 and Table~1]{Raghava} gives a polynomial relation
between this function and the modular unit $h$ in \eqref{parameter42}.
In the notation of \eqref{tracepair}, the level-$42$ formula in his
table takes the form $h^{-1}+64h=\Phi(j)$. We originally obtained the quartic by comparing
forms of weight twelve, as described in Section~\ref{longcheck}.
The proof given here uses Raghava's relation, which we rederive,
and identifies the quotient $J/g$ with $4j-1$.
Differentiating the resulting identity explains why these particular
factors occur in the quartic.

We have not found a previous elementary proof at conductor $42$
that combines this differential with the two character sums, the
independent parity calculation and a direct proof of the newform
property. The possible novelty lies in the identification of $J/g$ and the
way these steps fit together. The modularity statements, the eta
expressions and the polynomial trace formula all have prior sources,
and our search cannot establish priority for the first elementary proof.

\section{A differential from three theta functions}\label{theta}

We begin by deriving the product identities that will be used in
both examples.
For the finite products write $P_j(Q)=\prod_{h=1}^j(1-Q^h)$,
with the empty product equal to one. The identity we need is
Jacobi's triple product in the form
\begin{equation}\label{jac}
 J(z;Q)=\sum_{n\in\Z}(-z)^n Q^{n(n-1)/2}
       =P(Q)\prod_{h\ge1}(1-zQ^{h-1})(1-z^{-1}Q^h).
\end{equation}
Indeed, in $\prod_{h=0}^{m-1}(1+wQ^h)$ the coefficient of $w^j$
for $0\le j\le m$ equals
\[
 Q^{j(j-1)/2}\frac{P_m(Q)}{P_j(Q)P_{m-j}(Q)}.
\]
This follows by induction on $m$, since after taking a common
denominator the two contributions use
$(1-Q^{m-j})+Q^{m-j}(1-Q^j)=1-Q^m$.
On setting $m=2l$, $w=-zQ^{-l}$ and dividing both sides by
$(-z)^l Q^{-l(l+1)/2}$, the product becomes
$\prod_{h=1}^{l}(1-zQ^{h-1})(1-z^{-1}Q^h)$.
In the corresponding sum, the term with index $j=l+n$ becomes
$(-z)^n Q^{n(n-1)/2}P_{2l}/(P_{l+n}P_{l-n})$.
For each fixed power of $Q$ only finitely many $n$ matter, and the
last quotient tends coefficientwise to $1/P(Q)$, proving~\eqref{jac}.

Specializing $Q=q^8$ in Jacobi's identity gives the three series
\begin{align*}
 A(q)&=qJ(-1;Q)=\sum_{n\in\Z}q^{(2n+1)^2},\\
 B(q)&=J(-q^4;Q)=\sum_{n\in\Z}q^{4n^2},\\
 R(q)&=J(q^4;Q)=\sum_{n\in\Z}(-1)^nq^{4n^2}.
\end{align*}
On evaluating the products on the right of \eqref{jac} we obtain
\begin{equation}\label{triple}
 ABR=2qP(q^8)^3,\qquad R=\frac{P(q^4)^2}{P(q^8)},
       \qquad f=\frac12 ABR^2 .
\end{equation}
To see the cancellation in the first equality, note that $A=2qP(Q)\prod_{h\ge1}(1+Q^h)^2$, while
$BR=P(Q)^2\prod_{h\ge1}(1-Q^{2h-1})^2$, so the extra products cancel upon separating the even factors of $P(Q)$.
All these series represent analytic functions for $0<|q|<1$,
and none of $A,B,R$ vanishes there.
In fact the logarithm of the tail of each product converges
absolutely and locally uniformly by the power series for $\log(1-z)$.

\begin{lemma}\label{dup}
For the operator $D=q\,\dd/\dd q$ and the parameter
$t=A/B=2q+O(q^5)$ the following three identities hold
\begin{equation}\label{diff}
 B^4=A^4+R^4,\qquad
 \frac{Dt}{t}=R^4,\qquad
 \frac{Dt}{2\sqrt{1-t^4}}=f .
\end{equation}
Throughout the proof we choose the square root whose constant term
is one.
\end{lemma}
\begin{proof}
Write $A_2=A(q^2)$ and use the same subscript for the other series.
Separating the pairs of summation indices according to parity gives
\begin{equation}\label{halve}
 B^2+R^2=2B_2^2,\qquad B^2-R^2=2A_2^2,\qquad A^2=2A_2B_2 .
\end{equation}
In the first two sums the integer indices have equal or opposite
parity, respectively. Their half-sum and half-difference run
independently through integers or through half-integers.
For the last sum the half-sum and half-difference of two odd
integers run through pairs of integers of opposite parity.
Multiplying the first two identities and using the third to replace
$4A_2^2B_2^2$ by $A^4$ proves the quartic relation.

Writing $u=t(q^2)$ and $H(q)=Dt(q)/t(q)$, we obtain
$t^2=2u/(1+u^2)$ by dividing the identities in \eqref{halve}.
Logarithmic differentiation, with a factor of two from the chain
rule applied to $t(q^2)$, now yields
\[
 H(q)=\frac{1-u^2}{1+u^2}H(q^2).
\]
Since $R^2=B_2^2(1-u^2)$ and $R_2^4=B_2^4(1-u^4)$, the
quotient $H/R^4$ has constant term one and is unchanged by $q\mapsto q^2$.
A first nonconstant term would double its degree under that substitution,
so the quotient is identically one.
Finally, the quartic relation gives $\sqrt{1-t^4}=R^2/B^2$, so that
\eqref{triple} gives the last identity of~\eqref{diff}.
\end{proof}

\section{From a congruence to an exact trace}\label{trace}

The following coefficient calculation isolates the part of the
method that is independent of the particular theta functions.
A rational number is called $p$-integral if $p$ does not divide its
denominator in lowest terms.

\begin{lemma}\label{transfer}
Let $p$ be odd, put $m=(p-1)/2$, and suppose that $G(T)$ is a
polynomial with $G(0)=1$. Let $t=cq+O(q^2)$, where $G$ and $t$
have $p$-integral coefficients and $c$ is nonzero modulo $p$.
Then, with the square root of constant term one,
\begin{equation}\label{transferid}
  [q^p]\frac{Dt}{c\sqrt{G(t)}}\equiv
         [T^{p-1}]G(T)^m\pmod p .
\end{equation}
\end{lemma}
\begin{proof}
The square root and its reciprocal have $p$-integral coefficients,
since solving recursively for each new coefficient of the root
requires division only by two. For $V(T)=1/\sqrt{G(T)}$ the identity $V=G^mV^p$ shows that
$V$ agrees with $G^m$ through degree $p-1$ modulo $p$, since
the nonconstant terms of $V^p$ have degree at least $p$ after reduction.
For $0\le j<p-1$, the coefficient of $q^p$ in
$t^jDt=D(t^{j+1})/(j+1)$ vanishes modulo $p$.
The term $t^{p-1}Dt/c$ contributes $c^{p-1}\equiv1$, since
multiplication by $c$ permutes the nonzero residues.
Terms of higher degree cannot reach the indicated power of $q$.
\end{proof}

For a monic cubic $C(X)$ over $\F_p$ the trace defined by subtracting
the affine count on $y^2=C(x)$ from $p$ satisfies
\begin{equation}\label{finite}
 p-\#\{(x,y)\in\F_p^2:y^2=C(x)\}
      \equiv [X^{p-1}]C(X)^m\pmod p .
\end{equation}
Indeed, the number of ordinates over $x$ is congruent to
$1+C(x)^m$. The $m$ nonzero squares are precisely the roots of
$Z^m-1$, since they all satisfy the equation and a polynomial has
at most its degree in roots. Every other nonzero element has
$m$th power $-1$ by the same permutation argument as above.
In the sum of $C(x)^m$ over $x$, the constant term contributes zero
modulo $p$. For a positive exponent $k<2(p-1)$ different from $p-1$,
some nonzero $v$ has $v^k\ne1$, by reducing $k$ modulo $p-1$ and
counting roots. Multiplying the summation variable by $v$ leaves the set of terms
unchanged and multiplies the sum by $v^k$, so the sum vanishes.
The exponent $p-1$ contributes $-1$, and no higher multiple can occur
since $3m<2(p-1)$.

Applying \eqref{transferid} to \eqref{diff} and comparing with
\eqref{finite} now gives
\begin{equation}\label{binom}
 \begin{aligned}
b(p)&\equiv[T^{p-1}](1-T^4)^m=[X^{p-1}](X^3-X)^m\\
    &=\begin{cases}
         0&\text{if $m$ is odd},\\
         (-1)^{m/2}\binom{m}{m/2}&\text{if $m$ is even}
         \end{cases}
       \equiv t_p\pmod p .
\end{aligned}
\end{equation}
To lift this congruence, we shall obtain a second description
of the product that will also give the full Euler factors.

\section{The sum over Gaussian integers}\label{gaussian}

Differentiating \eqref{jac} in $z$ at $1$ gives $-P(Q)^3$ on the
product side. Pairing indices $-k$ and $k+1$ on the series side
and using $f=qP(Q)^3R$ yields
\begin{equation}\label{binary}
 f=\sum_{\substack{k\ge0\\j\in\Z}}(-1)^{k+j}(2k+1)
                     q^{(2k+1)^2+4j^2}.
\end{equation}
We call a Gaussian integer $\alpha=a+bi$ of odd norm
$N\alpha=a^2+b^2$ primary if $a$ is odd, $b$ is even and
$a+b\equiv1\pmod4$.
Exactly one of $\alpha,-\alpha,i\alpha,-i\alpha$ is primary,
since a rotation puts the odd coordinate first and a choice of
sign fixes the sum modulo four.
Conjugation preserves this condition because twice the even coordinate
is divisible by four, and multiplication preserves it as well. For multiplication, the sum of the two coordinates
differs from the product of the original sums by twice the product
of the even coordinates.

For $r=2k+1$ and $s=2j$, the primary representative of $r+si$
is $(-1)^{k+j}(r+si)$.
Every primary integer occurs exactly once in this way, and conjugation
cancels the imaginary parts. We conclude that
\begin{equation}\label{primary}
 b(n)=\sum_{\substack{\alpha\ {\rm primary}\\ N\alpha=n}}\alpha ,
\end{equation}
with the empty sum interpreted as zero.

\subsection{Factorization and the lift}
The factorization in $\Z[i]$ that we need follows from a short
Euclidean argument.
Rounding both coordinates of a quotient to the nearest integers
leaves a remainder of norm at most half the divisor norm.
The Euclidean algorithm therefore gives greatest common divisors
as linear combinations. An irreducible element dividing a product
must divide one factor, by using such a combination if it is coprime
to the other. Factoring by decreasing norm and cancelling these primes
gives existence and uniqueness up to order and the four units of norm one.

If an odd rational prime $p$ factors nontrivially, the factors must
have norm $p$. This is impossible for $p\equiv3\pmod4$ by reduction
of two squares modulo four.
For $p\equiv1\pmod4$, pairing inverses in the product of the
nonzero residues leaves $1$ and $-1$, so $(p-1)!\equiv-1\pmod p$.
Pairing opposite residues in the same product shows that
$h=((p-1)/2)!$ satisfies $h^2\equiv-1\pmod p$.
The product $(h+i)(h-i)$ is divisible by $p$ although neither factor
is divisible by $p$, so $p$ must split in $\Z[i]$.
Writing $p=\pi\bar\pi$ with $\pi$ primary gives two nonassociate
primes because its coordinates are nonzero and of opposite parity.

It follows from \eqref{primary} that $b(p)$ is either zero or
$\pi+\bar\pi$. In either case the coefficient is even, and $|\pi|=\sqrt p$ in the
split case gives the uniform bound $|b(p)|\le2\sqrt p$.
The three distinct zeros of $x^3-x$ each give one ordinate, while
every other abscissa gives zero or two. The number of affine points therefore lies between $3$ and $2p-3$
and is odd, so $t_p$ is even and satisfies $|t_p|\le p-3$.
The difference in \eqref{binom} is divisible by $2p$, yet
\[
             |b(p)-t_p|\le 2\sqrt p+p-3<2p .
\]
This proves the exact identity for every odd prime, including three.

As a check on the sign, suppose $p=4k+1=a^2+b^2$ with $a\equiv1\pmod4$.
Then $k\equiv b/2\pmod2$ by reduction modulo eight, so the
primary real part is $(-1)^k a$.
Equation \eqref{binom} recovers Gauss's congruence
$\binom{2k}{k}\equiv2a\pmod p$ without assuming it in the proof.

\subsection{All indices and the bad factor}
For coprime positive odd integers $n_1,n_2$, each primary element
of norm $n_1n_2$ factors uniquely into primary elements of the two
norms. Indeed its prime factors divide $n_1n_2$ in $\Z[i]$ and
group uniquely according to which integer they divide.
Choosing the primary associate in each group removes the remaining
ambiguity from the units of $\Z[i]$.
This proves multiplicativity in \eqref{primary}, which extends to
even indices since all even coefficients vanish.

For a split prime the primary elements of norm $p^j$ are
$\pi^h\bar\pi^{\,j-h}$ with $0\le h\le j$.
For an inert prime there are none at odd exponents and the sole
element of norm $p^{2h}$ is $(-p)^h$.
Summing the geometric series in these cases and including the constant term gives
\begin{equation}\label{localseries}
 \sum_{j\ge0} b(p^j)Z^j =
 \begin{cases}
 (1-b(p)Z+pZ^2)^{-1}&\text{for odd $p$},\\
 1&\text{for $p=2$}.
 \end{cases}
\end{equation}
For $\sigma=\Re s>3/2$ the series of absolute values is bounded by
$\sum_{\alpha\ne0}(N\alpha)^{1/2-\sigma}$ over $\Z[i]$.
The shell $\max(|a|,|b|)=h$ has $8h$ points and $N\alpha\ge h^2$,
so the bound converges. This justifies multiplying all the local
series and proves the equality between the two expansions
in~\eqref{euler}. The identification at two on the curve side
is given in Section~\ref{local}.

\section{The transformation law and the cusps}\label{modular}

To follow the action of integer matrices, introduce the theta functions of the variable $z\in\Hh$ given by
\[
 U(z)=\sum_{n\in\Z}e^{\pi iz(n+1/2)^2},\quad
 V(z)=\sum_{n\in\Z}e^{\pi izn^2},\quad
 W(z)=\sum_{n\in\Z}(-1)^ne^{\pi izn^2}.
\]
At $z=8\tau$ their values are respectively $A,B,R$, so that
$f(\tau)=F(8\tau)$ for the product $F=UVW^2/2$.
The computations of the transformation law will use the following
three matrices in $\SL$
\[
 S=\mat{0}{-1}{1}{0},\qquad T=\mat{1}{1}{0}{1},
       \qquad L=ST^{-2}S^{-1}=\mat{1}{0}{2}{1}.
\]
For a real matrix $M=\sm{a}{b}{c}{d}$ of positive determinant
we use the weight-two action
\[
   (g|M)(z)=\frac{\det M}{(cz+d)^2}g\left(\frac{az+b}{cz+d}\right).
\]
Direct substitution gives the composition rule $(g|M)|M'=g|(MM')$
and shows that scalar matrices act trivially. We write $\Gam(N)$ for the subgroup of $\SL$ consisting of those
matrices whose lower left entry is divisible by $N$. A cusp form of weight two and trivial character is a
holomorphic function $g$ fixed under this action of $\Gam(N)$
with the following expansions. For each $\gamma\in\SL$, the function
$g|\gamma$ must have a convergent series at infinity in positive
integral powers of $e^{2\pi iz/w}$, where $w$ is the least positive
integer such that $\gamma T^w\gamma^{-1}\in\Gam(N)$.
For a nonzero form the order at the cusp is the least exponent
with nonzero coefficient in this series.
Every rational cusp occurs as $\gamma\infty$ by the Euclidean
algorithm, and the lower left entry of the conjugate equals $-c^2w$,
where $c$ is the lower left entry of $\gamma$.
The width at this cusp is therefore $w=N/\gcd(N,c^2)$.

\subsection{The two transformations}
Direct substitution into the three series gives, with $\zeta=e^{\pi i/4}$,
\begin{equation}\label{transl}
       (U,V,W)(z+1)=(\zeta U,W,V)(z).
\end{equation}
For inversion we will use the identity
\begin{equation}\label{inversion}
      (U,V,W)(-1/z)=\sqrt{-iz}\,(W,V,U)(z)
\end{equation}
only in products of even degree or ratios of equal degrees.
It suffices to establish it for $z=iy$, $y>0$, with the positive
square root. The resulting product and quotient identities then hold
on $\Hh$ by uniqueness of power series.
Indeed the first nonzero term of a local series makes its zero
isolated, so agreement on an interval implies agreement locally and
then throughout the connected half-plane.

Here is a proof of the summation identity needed for \eqref{inversion}.
For $y>0$ and real $x$ the identity takes the form
\begin{equation}\label{poisson}
 \sum_{n\in\Z}e^{-\pi y(n+x)^2}
  =y^{-1/2}\sum_{m\in\Z}e^{-\pi m^2/y}e^{2\pi imx}.
\end{equation}
The Gaussian decay gives uniform convergence of both sums for
$0\le x\le1$.
Integration of the left side against $e^{-2\pi imx}$, followed
by the substitutions $u=n+x$, gives $I(m)$, where
\[
        I(\xi)=\int_{\mathbb R}e^{-\pi yu^2-2\pi i\xi u}\,\dd u .
\]
The integrable majorant $2\pi|u|e^{-\pi yu^2}$ permits
differentiation under the integral, after which integration by parts
gives $I'=-(2\pi\xi/y)I$. Squaring the positive integral at zero and using
polar coordinates gives $I(0)^2=2\pi\int_0^\infty r e^{-\pi yr^2}\,\dd r=1/y$.
It follows that $I(m)=y^{-1/2}e^{-\pi m^2/y}$, the coefficient on
the right of \eqref{poisson}.

To see why equal Fourier coefficients suffice, write $H$ for the
difference in \eqref{poisson}. For each integer $l\ge1$ the
nonnegative trigonometric polynomial
\[
   K_l(v)=l^{-1}\Big|\sum_{j=0}^{l-1}e^{2\pi ijv}\Big|^2
\]
has integral one on $[-1/2,1/2]$ by expansion of the square.
Since $K_l$ is a trigonometric polynomial, the calculation of the
Fourier coefficients implies that the integral of $H(x-v)K_l(v)$
over the same interval vanishes. For $\delta\le |v|\le1/2$, with $0<\delta<1/2$, the finite geometric sum gives the bound $K_l(v)\le1/(l\sin^2(\pi\delta))$.
Thus $|H(x)|$ is bounded by the oscillation of $H$ within distance
$\delta$ of $x$ plus $2\max|H|/(l\sin^2(\pi\delta))$.
Letting $l$ tend to infinity and then $\delta$ to zero proves
\eqref{poisson}. Substitution of $x=0$ and $x=1/2$, and interchange
of $y$ and $1/y$, now give \eqref{inversion} on the imaginary axis.

\subsection{A character on the even translations}\label{mult}
For any degree-four monomial in $U,V,W$, the action of $S$ gives
the negative of the monomial with $U,W$ interchanged.
The action of $T$ on the same monomial is given by \eqref{transl}.
Since $S,T$ generate $\SL$ by the Euclidean algorithm on the first
column, any matrix in $\SL$ merely permutes the factors and
multiplies the monomial by a constant of absolute value one.
To see that the permutation depends only on reduction modulo two,
label $U,V,W$ respectively by the lines spanned by
$(1,0)^{\rm t},(1,1)^{\rm t},(0,1)^{\rm t}$ over $\F_2$.
For $S,T$ the label of the resulting factor is the inverse image
of its original label, and the action on a product of matrices
has the same rule.

Let $\Gamma(2)$ consist of matrices congruent to the identity
modulo two. We shall check the multipliers on $T^2,L,-I$, which generate this
subgroup for the following elementary reason.
To verify this, take a first column $(a,c)^{\rm t}$, with $a$ odd
and $c$ even. If $|a|>|c|>0$, subtract the nearest even multiple
of $c$ from $a$ by left multiplication by a power of $T^2$.
The new absolute value is at most $|c|$, and equality is impossible
by parity. When $|c|>|a|$ a power of $L$ does the same for $c$.
At each step the larger absolute value decreases until $c=0$,
at which point the matrix is a signed even translation.

Applying \eqref{transl} and \eqref{inversion} to the four factors of $F$ gives
\[
            F|T^2=iF,\qquad F|L=-F .
\]
For the second identity, $S$ moves the square in $F$ to $U^2$,
which picks up the factor $(-i)^2$ under $T^{-2}$.
In any matrix $\gamma=\sm{a}{b}{c}{d}\in\Gamma(2)$ choose its sign
so that $a\equiv d\equiv1\pmod4$. This is possible since
$ad=1+bc\equiv1\pmod4$, and such choices are closed under products.
On the resulting matrices $b/2$ and $c/2$ are additive modulo four
by direct multiplication. Comparing the resulting character with the values on the three
generators gives
\begin{equation}\label{multiplier}
                       F|\gamma=i^{b/2}(-1)^{c/2}F .
\end{equation}
For $\gamma\in\Gam(32)$ the change $z=8\tau$ replaces $\gamma$
by $\sm{a}{8b}{c/8}{d}$ acting on $F$.
Its upper right entry is divisible by eight and its lower left
entry by four. Consequently $f|\gamma=f$ for the whole group, as required for trivial
character.
The same calculation with the lower left entry halved gives a
relation we shall need to prove newness
\begin{equation}\label{old}
                  f|\mat{1}{0}{16}{1}=-f .
\end{equation}

\subsection{The order at every cusp}\label{cusps}
We now let $\gamma=\sm{a}{b}{c}{d}$ range over $\SL$ and put
$h=\gcd(8,c)$.
Choose $\delta\in\SL$ with first column $(8a/h,c/h)^{\rm t}$,
which is primitive since $\gcd(a,c)=1$.
It follows by multiplication and determinants that
\[
   \mat{8}{0}{0}{1}\gamma
      =\delta\mat{h}{r}{0}{8/h},\qquad r\in\Z,\qquad
   (f|\gamma)(\tau)=\frac{h^2}{64}\,(F|\delta)
                        \left(\frac{h^2\tau+hr}{8}\right).
\]
The prefactor includes the division by eight converting
$F|\sm{8}{0}{0}{1}$ to $f$.
In the variable $e^{2\pi iz}$ only $U$ has positive order among
the three theta functions, and its order is $1/8$.
Let $k$ denote the number of factors $U$ in the transformed monomial
$F|\delta$.
The rule for labels in Section~\ref{mult} gives $k=2$ precisely
when the first column of $\delta$ reduces to $(0,1)^{\rm t}$,
that is, when $h<8$.
When $h=8$ the first coordinate of the column is odd, so that
the factor carried to $U$ has multiplicity one.
Measuring the leading order in the local variable $e^{2\pi i\tau/w}$ now gives
\[
        \frac{wh^2k}{64}=1,\qquad
        w=\frac{32}{\gcd(32,c^2)} .
\]
The two cases correspond to $wh^2=32$ for $h<8$ and $wh^2=64$ for $h=8$.
The expansions just computed involve convergent series in fractional
powers with a common denominator. Periodicity by $w$ forces every
nonintegral exponent in the cusp variable to have zero coefficient,
by comparing series before and after translation.
We have thus proved that the expansion at every cusp begins in
degree one, establishing cuspidality as well.

\section{Newness and the explicit map}\label{new}

\subsection{A maximum argument}\label{maximum}
Two matrices congruent modulo $N$ belong to the
same coset in $\Gam(N)\backslash\SL$, so the number of such cosets
is finite for every positive integer $N$.
Every point of $\Hh$ can be moved by $\SL$ into
\[
       \mathcal D=\{z:|\Re z|\le1/2,\ |z|\ge1\}.
\]
Choose the bottom row by minimizing $|cz+d|$ over coprime pairs $c,d$.
Any fixed upper bound first bounds $|c|\Im z$ and then $|d|$,
so the minimum exists. Completing the bottom row to a matrix gives
an image with greatest possible imaginary part $\Im z/|cz+d|^2$.
A translation puts it into the strip, and inversion would increase
its height if its modulus were less than one.
The translates of $\mathcal D$ by coset representatives therefore
meet all $\Gam(N)$-orbits.

An invariant holomorphic function having only nonnegative powers
in the cusp variables is constant. To see this, take its supremum
in absolute value on the finitely many translates just described.
The parts with bounded height in $\mathcal D$ are compact, and at
the top of each translate the function tends uniformly to its
constant term. Thus a maximum is attained either in $\Hh$ or at
the center of a cusp disk with its power series filled in.
At a maximum with nonzero value, the first nonconstant term of a
local power series could be made to point in the direction of the
constant term by choosing the argument of a small increment.
It would then dominate the remaining error and increase the modulus.
Thus the function is locally constant and hence constant everywhere,
with the case of zero maximum immediate.

For any cusp form $g$ of weight two and trivial character at level
$32$, the quotient $g/f$ satisfies these hypotheses.
Indeed $f$ never vanishes in $\Hh$ by \eqref{triple}, and its
simple zeros at all cusps suffice to cancel any possible poles.
The maximum argument makes $g/f$ constant and proves that the space
of cusp forms at level $32$ is one-dimensional.
Every cusp form of level dividing $16$ also belongs to this space,
since the widths at level $32$ are multiples of the earlier widths.
Since these forms are fixed by the matrix in \eqref{old}, its action
on $f$ forces each of them to vanish.
The old space, spanned by $g(d\tau)$ for forms of proper divisor
levels $M$ with $dM\mid32$, is therefore zero.
Consequently the new space, defined as the orthogonal complement
of the old space, is the whole space of cusp forms.

\subsection{The eigenvalue calculation}
For the trivial character at level $N$ the weight-two Hecke operator
in the usual normalization is defined by
\[
 (\mathcal T_n g)(\tau)=
 \sum_{\substack{ud=n\\u,d>0,\ (u,N)=1}}\frac{u}{d}
     \sum_{j=0}^{d-1}g\left(\frac{u\tau+j}{d}\right).
\]
When $n=p\mid N$ we also write $U_p$ for this operator.
At $N=32$ the finite inner sum selects precisely those Fourier
indices divisible by $d$, giving
\[
        [q^m]\mathcal T_n f
        =\sum_{\substack{u\mid(m,n)\\u\ {\rm odd}}}u\,b(mn/u^2).
\]
By multiplicativity it is enough to evaluate this identity on
prime powers. For an odd prime $p$ abbreviate the local coefficients and their
generating function by $B_j=b(p^j)$ and $H(Z)=\sum_{j\ge0}B_j Z^j$.
Using \eqref{localseries}, subtraction of two rational functions gives
\[
 \sum_{i,j\ge0}B_{i+j}X^iY^j
   =\frac{XH(X)-YH(Y)}{X-Y}=(1-pXY)H(X)H(Y).
\]
Dividing by $1-pXY$ and comparing the coefficients of $X^iY^j$ gives
$B_i B_j=\sum_{h=0}^{\min(i,j)}p^h B_{i+j-2h}$.
At two the only summand has $h=0$ and the identity follows from
the vanishing of the even coefficients. Putting the prime factors together gives $\mathcal T_n f=b(n)f$ for
every $n$, including the relation $U_2f=0$ at two.
Since $b(1)=1$ and the old space vanishes, this proves the asserted
normalized newform property.

\subsection{A parametrization in the same variables}\label{map}
The differential used to count points yields an additional
description of the connection with the curve. Introduce the following
two functions of the parameter and theta series
\begin{equation}\label{XY}
       X=t^{-2},\qquad Y=\frac{R^2}{B^2t^3}.
\end{equation}
The quartic relation and the derivative in \eqref{diff} give
\[
            Y^2=X^3-X,\qquad \frac{-DX}{2Y}=2f .
\]
In the variable $z=8\tau$, the quotient $X=V^2/U^2$
changes sign under $T^2$ and stays fixed under $L$, by
\eqref{transl} and \eqref{inversion}. Thus its multiplier on the
signed representatives of Section~\ref{mult} is $(-1)^{b/2}$,
which is one after the change of variable for $\Gam(32)$.
Differentiating invariance of $X$ shows that $DX$ transforms
with weight two, so $Y=-DX/(4f)$ is invariant as well.
The cusp calculation of Section~\ref{cusps} gives convergent Laurent
expansions for the ratios in \eqref{XY}, with at most finite poles,
since every theta factor has a nonzero leading coefficient.
Periodicity again makes the exponents integral in the local variable.

In particular these formulas give a nonconstant analytic
parametrization by modular functions, with rational series at infinity.
At a pole the equation forces the pole orders of $X,Y$ to be $2r,3r$
for some $r>0$, so the projective coordinates $[X/Y:1:1/Y]$
extend with value $[0:1:0]$.
At infinity $X\sim1/(4q^2)$ and $Y\sim1/(8q^3)$, giving precisely
this value. This also explains the factor two in the pullback of
the differential.

\section{The prime two and the conductor}\label{local}

\subsection{The minimal cubic and its Euler factor}
We give the local calculation explicitly because the exponent of
two cannot be read off from the presence of a cusp alone.
For the integral Weierstrass equation
\[
 y^2+(a_1x+a_3)y=x^3+a_2x^2+a_4x+a_6
\]
write $C_0(x)$ for the monic cubic obtained on completing the square.
To check integrality of the discriminant $\Delta=16\operatorname{disc}(C_0)$,
write $C_0=x^3+b_2x^2/4+b_4x/2+b_6/4$, where
$b_2=a_1^2+4a_2$, $b_4=a_1a_3+2a_4$ and $b_6=a_3^2+4a_6$.
The cubic discriminant gives
\[
 \Delta=-b_2^2(b_2b_6-b_4^2)/4-8b_4^3-27b_6^2+9b_2b_4b_6,
\]
where the numerator in the first term is divisible by four.
Under an admissible change $x=u^2x'+r$, $y=u^3y'+sx'+t$, with
$u\ne0$, the new completed cubic is $u^{-6}C_0(u^2x'+r)$.
The change divides each root difference by $u^2$ and the discriminant by
$u^{12}$. Thus our equation with $\Delta=64$ is minimal everywhere,
since no valuation can decrease by twelve and remain nonnegative.

The cubic is smooth at every odd prime because its roots are distinct,
and the point at infinity is always smooth by differentiation in the
homogenizing coordinate. In characteristic two the derivative of $x^3-x$ vanishes only at
$x=1$, and the unique singular point is $(1,0)$.
Writing the original coordinates as $X=1+x$, $Y=x+y$ moves this
point to the origin and gives
\begin{equation}\label{translated}
              y^2+2xy=x^3+2x^2+2x .
\end{equation}
The reduction $y^2=x^3$ has a cusp, so the reduction is additive.
By definition, the local polynomial in the Hasse--Weil series is
$1-t_pZ+pZ^2$ at a good prime, and one at an additive prime.
This verifies the factor at two in \eqref{euler} independently of
the conductor calculation.

\subsection{Resolving the cusp in two charts}\label{resolve}
We use the geometric convention of Tate \cite[\S\S0 and~6]{Tate}
and Husem\"oller \cite[Chapter~14, Definition~2.4]{Husemoller}.
For a minimal discriminant $\Delta_{\min}$ the conductor exponent is
\begin{equation}\label{defcond}
        f_p=v_p(\Delta_{\min})+1-m_p ,
\end{equation}
where $m_p$ counts the geometric irreducible components of the fiber
of a relatively minimal regular model, each counted once. In the
calculation below all multiplicities are one, so this number also
counts the connected components of the smooth part of the fiber.
With this convention the conductor of the curve is the product
of the local contributions $p^{f_p}$.
For an alternative definition using the action of inertia, the
identification with \eqref{defcond} is the Ogg--Saito theorem
\cite[Appendix~C, Proposition~16.2]{Silverman}.
No comparison theorem is needed to prove modularity in the
$L$-series formulation of Theorem~\ref{main}.

We spell out the geometric terms as they apply to this calculation.
The model is a projective family of equations with the given curve
over the rationals. To examine the fiber at $p$, we allow all residue
coordinates in an algebraic closure of $\F_p$.
Regularity at a closed point of this surface means that two local
parameters generate the ideal of quantities vanishing at that point,
including $p$ itself. At a smooth point of the reduced plane equation
one may take $p$ and one coordinate difference, since the nonzero
partial derivative lets one solve for the other difference
up to a unit. In particular the smooth fibers here have one component.

We use the numerical definition of relative minimality, which requires
that no smooth rational component in the fiber have self-intersection $-1$. In a reduced fiber consisting of two smooth components
$C_1,C_2$ of multiplicity one, the self-intersection of either
is the negative of their total intersection multiplicity.
Here this rule can be read directly from the defining equations.
If $u=0$ cuts out $C_1$ locally, the section $p$ of the ideal
of $C_1$ modulo its square has coefficient $p/u$ on $C_1$.
The sum of its orders is the degree of the conormal line, whose
negative is the self-intersection by definition.
At a meeting where $p=uv$ up to a unit, this order is the order
of $v$ along $C_1$, and away from the meetings it is zero.
Changing a local equation by a unit leaves the order unchanged.
Both components below are rational, so replacing a rational section
by another also leaves the total unchanged, since a rational function
on a projective line has equally many zeros and poles with multiplicity.

To separate the directions at the singular point of \eqref{translated},
adjoin the projective coordinates $[P:X':Y']=[2:x:y]$ and take the
closure of the graph away from the point.
In homogeneous coordinates $[x:y:z]$ the same rule reads
$[P:X':Y']=[2z:x:y]$, so it leaves the point at infinity unchanged.
This is a projective modification, unchanged wherever one of $2,x,y$
is a unit. At the point the quadratic terms give the conic
$(Y')^2=PX'$ in characteristic two, so the charts $P\ne0$ and
$X'\ne0$ cover all new directions.
Substituting $x=2u$, $y=2v$ in the first chart and cancelling the
common factor of four gives
\[
                 v^2+2uv=2u^3+2u^2+u .
\]
The special fiber in this chart is the smooth curve $u=v^2$.
In the second chart put $2=xw$, $y=xv$ and cancel $x^2$ to obtain
\begin{equation}\label{chart}
       2=xw,\qquad v^2+2v=x+2+w .
\end{equation}
To justify the cancellations, we check that neither chart acquires
an extraneous component on the exceptional locus.
In the first chart the equation is monic in $v$, so multiplication by
two is injective in its coordinate ring.
In the second chart eliminating $w$ gives the single equation
$x(v^2+2v-x-2)=2$, whose polynomial is not divisible by $x$.
Thus if a multiple by $x$ is divisible by that polynomial, cancellation
of $x$ in the polynomial ring gives the same divisibility before
multiplication. This proves that the two resulting equations describe the graph
closure in their respective charts.

After reduction modulo two the two equations in \eqref{chart} become
$xw=0$ and $v^2=x+w$.
The new component is $x=0,\ w=v^2$, completing the first chart
to the conic, and the original component is $w=0,\ x=v^2$.
The latter is the parametrized cusp $(x,y)=(v^2,v^3)$ with its
point at infinity. The two parametrizations show that both components are smooth and
rational, and the equation $xw=0$ gives each multiplicity one. They meet only at $x=w=v=0$, where the total surface is regular
because $2=xw$ and $w=v^2+2v-x-2$ put both $2,w$ in the ideal
generated by $x,v$. On each component the other has local equation
$v^2=0$ at their meeting. Thus each self-intersection is $-2$,
so the model is relatively minimal and $m_2=2$.
We obtain $f_2=6+1-2=5$, and the good primes have exponent zero.
Together with the newform calculation this completes the proof of
Theorem~\ref{main}.

\subsection{An independent analytic check}
The scale $32$ can also be read directly from the functional
equation, with no use of any surface terminology.
In the variable $z$ we have $UVW=2\eta^3$ by \eqref{triple}, so
\eqref{inversion} and positivity on the imaginary axis give
$\eta(i/y)=\sqrt y\,\eta(iy)$ for $y>0$.
Applying this relation to the two factors of $f$ gives
\[
       f\left(\frac{i}{32y}\right)=32y^2 f(iy).
\]
On rescaling the argument by writing $M(u)=f(iu/\sqrt{32})$ we obtain
$M(1/u)=u^2M(u)$.
Integrating each exponential for $\Re s>3/2$, justified by
absolute convergence in \eqref{euler}, and substituting $u\mapsto1/u$
on the part below one gives
\[
 \left(\frac{\sqrt{32}}{2\pi}\right)^s\Gamma(s)L(E,s)
  =\int_0^\infty M(u)u^{s-1}\,\dd u
  =\int_1^\infty M(u)(u^{s-1}+u^{1-s})\,\dd u ,
\]
where $\Gamma(s)=\int_0^\infty e^{-v}v^{s-1}\,\dd v$ for $\Re s>0$.
Exponential decay at infinity permits expansion in powers of $s-s_0$
under the last integral on each bounded disk, so it defines an entire
function invariant under $s\mapsto2-s$.
A different positive scale $Q$ would multiply it by $(Q/32)^{s/2}$,
which precludes this symmetry unless $Q=32$, since the integral is
positive for real $s$.

\section{What extends to a Frey curve?}\label{frey}

One motivation for the present investigation is to understand how far
elementary methods can take us toward a proof of Fermat's Last Theorem.
In particular, we ask whether the arguments developed here admit a
sufficiently uniform extension to establish the modularity of the
Frey curves arising from a hypothetical counterexample.

We distinguish the comparison of coefficients from the construction
of the modular form. The first part is particularly favorable for a
cubic with three rational roots, as the next proposition shows.

\begin{proposition}\label{split}
For integers $A,B$ with $AB(A+B)\ne0$, consider the curve and polynomial
\[
 E_{A,B}:\quad y^2=x(x-A)(x+B),\qquad
 G(T)=(1-AT^2)(1+BT^2).
\]
Let $g=\sum_{n\ge1}a(n)q^n$ be a normalized weight-two cusp
eigenform of level $N$, trivial character and integral coefficients.
Fix an odd prime $p\nmid NAB(A+B)$, and write $t_p(E_{A,B})$ for
its projective trace $p+1-\#E_{A,B}(\F_p)$.
Suppose that $a(p)$ is even and that a $p$-integral series
$t=cq+O(q^2)$ with $c$ a unit modulo $p$ satisfies
\begin{equation}\label{test}
      [q^p]g\equiv [q^p]\frac{Dt}{c\sqrt{G(t)}}\pmod p .
\end{equation}
Then the coefficient agrees exactly with the trace, so
$a(p)=t_p(E_{A,B})$.
\end{proposition}
\begin{proof}
The substitution $x=T^{-2}$ turns the cubic on the right into $T^{-6}G(T)$.
Thus for $m=(p-1)/2$ the coefficient of $x^{p-1}$ in its $m$th
power is exactly $[T^{p-1}]G(T)^m$.
By \eqref{finite} and Lemma~\ref{transfer}, \eqref{test} gives the
required congruence between the coefficient and trace modulo $p$.
The three distinct roots give an even trace of absolute value at
most $p-3$, by the count in Section~\ref{gaussian}.

To obtain a bound for the Fourier coefficient, consider the
supremum $K=\sup_{z\in\Hh}\Im z\,|g(z)|$.
This positive number is finite because the expression is
$\Gam(N)$-invariant, and in each translate of $\mathcal D$ used
in Section~\ref{maximum} it becomes $\Im z\,|(g|\gamma)(z)|$,
which tends to zero at the top by cuspidality.
Comparing coefficients of $q$ identifies the Hecke eigenvalue at $p$
with $a(p)$, giving
\[
       a(p)g(z)=p\,g(pz)+p^{-1}\sum_{j=0}^{p-1}g((z+j)/p).
\]
Multiplying absolute values by $\Im z$ bounds each of the $p+1$
contributions by $K$. Taking the supremum and dividing by $K$ therefore gives $|a(p)|\le p+1$. The difference from the trace is now a multiple of
$2p$ of absolute value at most $2p-2$, and hence vanishes.
\end{proof}

In particular, a differential identity with the appropriate integral
parameter would give \eqref{test}. A congruence argument still has
to produce such a parameter or an independent coefficient comparison,
and to prove evenness on the form side.
The rational roots alone prove evenness only on the curve side.

\subsection{A squarefree-level obstruction}\label{obst}
A single eta quotient has no zeros on $\Hh$, even when some
exponents are negative. At the levels relevant to the Frey curve
this already prevents any identification with the required
eigenform. The conclusion for eta quotients follows from the
classification of Martin and Ono \cite[Theorem~1]{MartinOno}.
We include a direct proof giving the stronger obstruction for
any nonvanishing candidate. The cusp calculation is the elementary
squarefree case of the Atkin--Lehner argument discussed by
Brunault \cite[after Theorem~1.2]{Brunault}.

\begin{theorem}\label{nowhere}
Suppose that $N$ is squarefree and $g=q+O(q^2)$ is a weight-two
cusp form of trivial character on $\Gam(N)$.
Assume that for each prime $p\mid N$ we have $U_pg=\ve_p g$ with
$\ve_p\in\{1,-1\}$.
If $g$ has no zeros in $\Hh$, then
\begin{equation}\label{necessary}
          \prod_{p\mid N}(p+1)=6\cdot2^{\omega(N)},
\end{equation}
where $\omega(N)$ counts the prime divisors.
In particular the only possible levels are $11,14,15$.
\end{theorem}
\begin{proof}
We first prove the needed involution relation from the Euler factors.
For a prime $p\mid N$ put $M=N/p$ and choose integers $u,v$ with
$pu-Mv=1$. We shall use the matrices of determinant $p$ given by
\[
    W_p=\mat{pu}{v}{N}{p},\qquad
    B_j=\mat{1}{j}{0}{p}\quad (0\le j<p).
\]
The matrix $W_p$ has determinant $p$, normalizes $\Gam(N)$ and
has square in $p\Gam(N)$.
Indeed its square divided by $p$ is integral with lower left
entry $N(u+1)$ and determinant one.
For $\gamma=\sm{a}{b}{Nc}{d}\in\Gam(N)$ the entries of
$W_p\gamma\,\operatorname{adj}(W_p)$ are divisible by $p$, since
modulo $p$ the outer matrices are strictly upper triangular and
$\gamma$ is upper triangular.
The lower left entry after division is
$N(a+pc-Mb-d)$, so conjugation maps the group into itself.
Since conjugating twice is conjugation by an element of the group,
the inclusion must be an equality.

A complete list of representatives of $\Gam(N)\backslash\Gam(M)$
consists of $I$ and
\[
        C_j=p^{-1}W_pB_j=\mat{u}{uj+v}{M}{Mj+p}.
\]
For two matrices in $\Gam(M)$, multiplying one by the other's
inverse tests whether the determinant of their bottom rows is
zero modulo $p$. Thus the cosets are distinguished by the lines
of these rows over $\F_p$, and the displayed representatives give
all $p+1$ lines.
The sum of the translates of $g|W_p$ over these representatives
is fixed by $\Gam(M)$, since right multiplication permutes the
cosets and $g|W_p$ is fixed by $\Gam(N)$.
Using $W_pC_j=(W_p^2/p)B_j$ to evaluate each term, we find that this
sum equals
\[
              H=g|W_p+\sum_{j=0}^{p-1}g|B_j
                =g|W_p+\ve_p g .
\]
Applying the involution a second time gives $H|W_p=\ve_p H$ because $\ve_p^2=1$.
Moreover $W_p=\sm{u}{v}{M}{p}\sm{p}{0}{0}{1}$, where the first matrix
is in $\Gam(M)$, so $H|W_p=pH(pz)$.
To check the expansion of $H$ at infinity, observe that the first column of $W_p$ is $p(u,M)^{\rm t}$ with $(u,M)=1$,
so $W_p$ is a matrix in $\SL$ times $\sm{p}{r}{0}{1}$,
and the width of that column is $p$. Thus the expansion of
$H$ has only positive integral powers.
If $H$ were nonzero its first exponent would be multiplied by $p$,
contradicting $pH(pz)=\ve_p H(z)$. We have therefore proved the
involution relation for all cusp forms with the given $U_p$ eigenvalue
\begin{equation}\label{atkin}
                        g|W_p=-\ve_p g .
\end{equation}

For each divisor $D$ of $N$ take the product $W_D$ of the $W_p$
with $p\mid D$ in any fixed order, taking $W_1=I$.
Multiplication of matrices of the displayed shape for coprime divisors
shows inductively that
\[
    W_D=\mat{Da}{b}{Nc}{Dd},\qquad \det W_D=D,\qquad
                  Dad-(N/D)bc=1 .
\]
The greatest common divisor of the first column is $D$ since $D$
divides it and the determinant is $D$.
Completing the primitive column $(a,(N/D)c)^{\rm t}$ to a matrix
$\gamma_D\in\SL$ now gives $W_D=\gamma_D\sm{D}{r}{0}{1}$.
The width at this cusp is $D$ because $(c,D)=1$ and $N$ is squarefree.
Repeated use of \eqref{atkin} makes $g|W_D$ a nonzero constant times $g$.
Consequently $g|\gamma_D$ begins with a nonzero multiple of
$e^{2\pi iz/D}$, because composing with $z\mapsto Dz+r$ gives
order one in $e^{2\pi iz}$.

The matrices $\gamma_D T^j$ with $0\le j<D$, for all $D\mid N$,
represent all cosets of $\Gam(N)$ in $\SL$.
Within each set the width proves distinctness,
and different sets have different greatest common divisors of
the lower left entry with $N$. There are at most
$I_N=\prod_{p\mid N}(p+1)$ cosets, by the bottom-row line test at
each prime and squarefreeness. The list is therefore complete by the identity $\sum_{D\mid N}D=I_N$.

Let $P_g$ be the product of $g|\gamma$ over this list.
Right multiplication permutes the cosets, so
$P_g(\beta z)=(cz+d)^{2I_N}P_g(z)$ for
$\beta=\sm{a}{b}{c}{d}\in\SL$.
Each divisor contributes $D$ factors of order $1/D$ in
$e^{2\pi iz}$, making the total order $2^{\omega(N)}$.
By \eqref{triple}, \eqref{transl} and \eqref{inversion},
$\Delta_0=(UVW/2)^8=\eta(z)^{24}$ transforms with weight twelve
on $\SL$, has no zeros on $\Hh$ and has order one at infinity.
Thus $P_g^6/\Delta_0^{I_N}$ and its reciprocal are invariant and
holomorphic on $\Hh$ if $g$ is nowhere zero there.
If their orders at infinity were nonzero, one would tend to zero
and would be constant by the maximum argument of Section~\ref{maximum}
with $N=1$. This is impossible, and the resulting equality of
orders is \eqref{necessary}.

For at least three primes the product of $(p+1)/2$ is at least
$(3/2)\cdot2\cdot3=9$, whereas the required value is six.
A single prime must be eleven, and factoring $24$ as $(p+1)(r+1)$
for distinct primes gives the pairs $(2,7)$ and $(3,5)$.
The empty product also fails the required equality.
\end{proof}

\subsection{Application to the Fermat equation}
For a hypothetical primitive nonzero solution $a^\ell+b^\ell=c^\ell$
with prime $\ell\ge5$, arrange signs and order so that $b$ is
even and $a\equiv-1\pmod4$. This is possible by putting the three
signed powers on one side and reversing all signs if necessary.
With $A=a^\ell$, $B=b^\ell$, and $C=A+B=c^\ell$, the Frey curve
is precisely the curve $E_{A,B}$ in Proposition~\ref{split}.
We recall the local computation of Darmon, Diamond and Taylor
\cite[\S2.2]{DDT} to make the obstruction explicit.

Starting with the cubic of discriminant $16(ABC)^2$, we substitute
$x=4u$ and $y=8v+4u$ to obtain
\[
       v^2+uv=u^3+\frac{B-A-1}{4}u^2-\frac{AB}{16}u,
             \qquad \Delta'=2^{-8}(ABC)^2 .
\]
The two congruences $32\mid B$ and $A\equiv-1\pmod4$ ensure that
the new equation is integral. It is minimal at every prime dividing $ABC$.
Indeed $c_4=b_2^2-24b_4=A^2+AB+B^2$ for this equation is a unit
at all those primes by pairwise coprimality.
A scaling reducing the discriminant would divide $c_4$ by the fourth
power of the scale, impossible for an integral equation.
This scaling law follows directly from the completed monic cubic,
since $c_4$ is eight times the sum of the three squared root differences.
At an odd prime dividing $ABC$ exactly two roots of the original cubic
coalesce, giving a node. At two the reduced equation has a singular
point at the origin with two distinct tangent directions over the
algebraic closure, by the $uv$ term. The discriminant is a unit at every remaining prime, giving good reduction.
Thus the curve is semistable, with conductor
$N=\rad(|abc|)$, using exponent one for nodal reduction
\cite[Definition~24.31]{Sutherland}. Here $\rad(n)$ denotes the product
of the distinct prime divisors of $n$.
At each $p\mid N$ the local polynomial is $1-\ve_p Z$,
where $\ve_p$ is $1$ or $-1$ according as the tangents are rational
or conjugate.

Each of $|a|,|b|,|c|$ exceeds one, since two positive $\ell$th powers
cannot differ by one. Pairwise coprimality now forces at least
three distinct primes in $N$.
Any normalized cusp form at this conductor giving the full Euler
product must satisfy $U_pg=\ve_p g$ for each $p\mid N$, by comparing
the coefficients at $pn$ and $n$.
Theorem~\ref{nowhere} forces such a form to vanish somewhere in
$\Hh$. This excludes every single eta quotient, regardless of its
exponents, while leaving sums of products and other constructions open.

Our calculation takes place at the original conductor $N$. Proposition~\ref{split}
compares coefficients modulo a varying prime $p$, whereas Ribet's
level lowering to level two in the Fermat argument concerns a single
fixed prime $\ell$ \cite[Theorem~3.15 and its application]{DDT}. Even a
uniform proof of modularity would leave that step to be addressed.

\section{Two curves in the isogeny class of conductor 42}\label{pilot}

The obstruction in Theorem~\ref{nowhere} suggests testing a difference
of eta quotients at a squarefree level with three prime divisors.
In the preceding calculation we take $A=-1$, $B=64$, and $A+B=63$.
These numbers satisfy the local hypotheses on $A,B,A+B$, although
they do not form a solution of Fermat's equation.
The resulting curve and an integral minimal equation for it are
\[
   E_*:\quad y^2=x(x+1)(x+64),\qquad
   v^2+uv=u^3+16u^2+4u .
\]
The preceding discriminant calculation gives $\Delta_{\min}=2^4 3^4 7^2$,
so $E_*$ has conductor $42$. The tangent cone at two factors as $v(v+u)$.
At three and seven the original right side reduces to $x(x+1)^2$,
with tangent slopes at the node given by the square roots of $-1$.
Thus the local signs at $2,3,7$ are respectively $1,-1,-1$.

The second curve, which will arise when we transform the differential,
has the following two equivalent equations
\begin{equation}\label{secondcurve}
 E_0:\quad Y^2=w(w^2-31w+256),\qquad
     y_0^2+x_0y_0+y_0=x_0^3+x_0^2-4x_0+5 ,
\end{equation}
where $w=4x_0+12$ and $Y=8y_0+4x_0+4$.
The latter equation is the curve $E_{42A}$ in Alaca, Alaca and
Aygin \cite[Table~3]{Alaca}. Its discriminant $-2^8\cdot3^2\cdot7$
proves minimality by the scaling argument of Section~\ref{local}.
At two, translating $(1,1)$ to the origin gives tangent cone
$y_0(y_0+x_0)$ in the translated variables.
At three and seven, the first cubic in \eqref{secondcurve} has
a double root $31/2$, which reduces to $2$ and $5$, respectively.
These residues are nonsquares in their fields, so the node is
nonsplit in each case. This gives the same conductor and the
same three local signs as for $E_*$.

For reference, the Cremona labels of $E_0,E_*$ are $42\mathrm{a}1$
and $42\mathrm{a}2$, respectively \cite{LMFDB}.
To see the second identification directly, substituting
$x=4x_1-20$, $y=8y_1+4x_1+4$ in $E_*$ gives
$y_1^2+x_1y_1+y_1=x_1^3+x_1^2-84x_1+261$.

Write $\eta_d=\eta(d\tau)$ and arrange the divisors of $42$ in the order
$\mathcal L=(1,2,3,6,7,14,21,42)$.
We use the two-term expression of Alaca, Alaca and Aygin
\cite[Table~4]{Alaca} for the level-$42$ newform. Their formula supplies
the candidate, and we prove the required properties directly.
\newpage
\begin{theorem}\label{fortytwo}
For the exponent vectors $r=(-1,2,2,-1,-1,2,2,-1)$ and
$s_d=1-r_d$ indexed by $d\in\mathcal L$, define the series
\begin{equation}\label{form42}
   g=g_1-g_2=\prod_{d\in\mathcal L}\eta_d^{r_d}
              -\prod_{d\in\mathcal L}\eta_d^{s_d}
        =\sum_{n\ge1}a(n)q^n .
\end{equation}
Then $g$ is a normalized weight-two newform of trivial character
at level $42$, and $L(E_*,s)=L(E_0,s)=L(g,s)$ with all local factors included.
To describe the associated differential explicitly, put
\begin{equation}\label{parameter42}
 h=\prod_{d\mid21}\left(\frac{\eta_{2d}}{\eta_d}\right)^3,
 \qquad J=\frac{Dh}{h},\qquad Z=\frac{J+g}{4g}.
\end{equation}
The resulting parameter $Z=q^{-1}+O(1)$ satisfies the quartic differential equation
\begin{equation}\label{quartic42}
           (DZ)^2=g^2 Q(Z),\qquad
           Q(X)=(X-4)(X-1)(X^2+3X+4).
\end{equation}
\end{theorem}

To see how one might find this quartic, begin with the product
$h$ in \eqref{parameter42}, which pairs each odd divisor of $42$
with its double. Its logarithmic derivative $J$ has
nonzero constant term at every cusp, while $g$ has a simple zero
there, as we shall verify in Section~\ref{extend42}. Thus $J/g$ has
the right orders at the cusps, although interior zeros of $g$ could
still give additional poles.
Normalizing the ratio to have leading term $q^{-1}$ and zero
constant term gives
\[
                Z=q^{-1}+2q+2q^2+3q^3+O(q^4).
\]
If $(DZ/g)^2$ is a polynomial in $Z$, its pole at infinity forces
degree four. Matching the coefficients from $q^{-4}$ through $q^0$
gives $X^4-2X^3-7X^2-8X+16$, which factors as in \eqref{quartic42}.
This observation predicts the equation but leaves its proof open.

We first explain why this quartic answers the point-count question.
Sections~\ref{proof42} and~\ref{analytic42} will establish the
differential equation and the newform assertion independently of
point counting.

\subsection{From the quartic to the curve}
Assume for the moment the newform assertion and \eqref{quartic42}.
Let $p\nmid42$, write $m=(p-1)/2$, and denote the quadratic character
of $\F_p$ by $\chi$, with $\chi(0)=0$.
The expansions of $g_1,g_2$ begin with $q,q^3$, respectively,
and $J=4+O(q)$ has integral coefficients by the product for $h$.
Hence $t=1/Z=4g/(J+g)=q+O(q^2)$ has $p$-integral coefficients,
since the denominator has constant term four. By \eqref{quartic42}
we have $Dt=g\sqrt{t^4Q(1/t)}$, where the leading terms fix the sign.
Applying the coefficient calculation of Lemma~\ref{transfer} now gives
\[
 a(p)\equiv [T^{p-1}]\big(T^4Q(1/T)\big)^m
   =[X^{p-1}]Q(X)^m
   \equiv -1-\sum_{X\in\F_p}\chi(Q(X))\pmod p .
\]
The middle coefficient is unchanged on reversing the polynomial,
while the extra $-1$ accounts for the leading term of degree
$2(p-1)$ in the power sum.

For $X\ne1$ the fractional linear substitution $w=8(1-3/(X-1))$
gives the following identity upon clearing denominators
\[
 w(w^2-31w+256)=\frac{24^2 Q(X)}{(X-1)^4}.
\]
The substitution gives a bijection from $\F_p\setminus\{1\}$ onto $\F_p\setminus\{8\}$. The omitted cubic value at eight is $24^2$,
and the omitted quartic value is zero.
Thus the omitted square absorbs exactly the extra $-1$ in the
power sum, giving $a(p)\equiv t_p(E_0)\pmod p$.

For the passage to $E_*$ we use an identity of character sums.
For every odd prime $p$ and any $\alpha,\beta\in\F_p$ with
$\beta\ne0$, we have the identity
\begin{equation}\label{twocubic}
 \sum_w\chi\big(w(w^2+\alpha w+\beta)\big)
 =\sum_z\chi\big(z((z-\alpha)^2-4\beta)\big).
\end{equation}
Indeed the left side is the sum of $\chi(w+\alpha+\beta/w)$ over $w\ne0$.
Each $z$ occurs $1+\chi((z-\alpha)^2-4\beta)$ times, and the
sum of $\chi(z)$ over the whole field vanishes.
Taking $\alpha=-31$, $\beta=256$ yields $z(z-1)(z+63)$, which
becomes the cubic of $E_*$ under $z=x+1$.
Consequently $t_p(E_0)=t_p(E_*)$ as integers for every $p\nmid42$,
even before the congruence for $a(p)$ is lifted.
This distinction matters because $E_*$ has three rational roots,
whereas the cubic defining $E_0$ need not split modulo $p$.

\subsection{The parity needed for equality}\label{parity42}
Jacobi's product \eqref{jac} gives the following two series expansions
\[
   \frac{\eta_{2d}^2}{\eta_d}
      =\sum_{\substack{u>0\\u\ {\rm odd}}}q^{du^2/8},
   \qquad
   \frac{\eta_d^2}{\eta_{2d}}
      =\sum_{v\in\Z}(-1)^v q^{dv^2}.
\]
These follow respectively by pairing the equal terms in
$q^{d/8}J(-1;q^d)/2$ and by taking $J(q^d;q^{2d})$ in \eqref{jac}, where the two-argument function $J$ denotes the Jacobi series.
The second series reduces to one modulo two by pairing opposite
nonzero indices. All reductions may be taken in the ring of integral
series in $q^{1/8}$.
In $g_1$ the first series occurs for $d=1,7$, and in $g_2$ it
occurs for $d=3,21$. After reduction modulo two the exponents in the latter product
are $3(u^2+7v^2)/8$, which are integral multiples of three. Hence $a(p)$ has the parity
of the number of positive odd solutions of $u^2+7v^2=8p$.

For each solution there is exactly one choice of the sign of $u$
for which $u\equiv v\pmod8$. Indeed $u^2\equiv v^2\pmod{16}$,
and one of $u-v,u+v$ is divisible by two but not by four,
so the other is divisible by eight.
With that choice of sign, the pairs correspond bijectively to the
following representations
\[
    b^2+7c^2=p,\quad b+c>0,\qquad
       b=(u+7v)/8,\quad c=(v-u)/8 .
\]
The inverse formulas $u=b-7c$, $v=b+c$ give odd coordinates
since $b,c$ have opposite parity.
Neither $b$ nor $c$ can vanish because $p$ is prime and $p\ne7$.
Of the four choices of signs exactly two satisfy $b+c>0$, since
$b+c$ is odd and simultaneous negation reverses its sign.
This proves that $a(p)$ is even, so the bound and lifting argument
of Proposition~\ref{split} give $a(p)=t_p(E_*)=t_p(E_0)$.
More explicitly, the difference $a(p)-t_p(E_*)$ is divisible by
$2p$ and has absolute value at most $(p+1)+(p-3)=2p-2$.

\section{Transformation laws at level 42}\label{proof42}

The symmetry among the eight cusps reduces the proof of
Theorem~\ref{fortytwo} to calculations with very few coefficients.
We establish the required transformation laws here, starting with
four eta quotients at level six. All the matrix calculations are
included so that one can check the proof by hand.

\subsection{Orders and multipliers at level six}\label{rho}
The product gives $\eta(z+1)=e^{\pi i/12}\eta(z)$, and the
imaginary-axis formula in Section~\ref{local} gives
$\eta(-1/z)=\sqrt{-iz}\,\eta(z)$ by uniqueness of power series.
In applying the inversion formula we always use the principal
square root.
For an integral weight $k$ and $\gamma=\sm{a}{b}{c}{d}\in\SL$,
we write $F|_k\gamma=(cz+d)^{-k}F(\gamma z)$. Whenever
$\gamma\in\Gam(N)$ and $j\mid N$, the change of variable
$z\mapsto jz$ gives $j\gamma z=\sm{a}{jb}{c/j}{d}(jz)$. The two transformations just
given therefore show that any quotient $F=\prod_{j\mid N}\eta_j^{e_j}$
of weight $k=\frac12\sum_j e_j\in\Z$ satisfies
$F|_k\gamma=\chi_F(\gamma)F$ for some constant multiplier.
Indeed every factor picks up a common square root times a constant,
and the slash rule makes $\chi_F$ a homomorphism.

We shall compute such constants on conjugates of translations.
For any $\gamma\in\SL$ with bottom left entry $c$, let
$w=N/\gcd(N,c^2)$. In the variable $e^{2\pi iz/w}$ the leading
exponent of $F|_k\gamma$ is
\begin{equation}\label{etaorder}
               \frac{w}{24}\sum_{j\mid N}e_j\,\frac{\gcd(j,c)^2}{j}.
\end{equation}
To verify this, set $b_j=\gcd(j,c)$ and factor
$\sm{j}{0}{0}{1}\gamma$ as in Section~\ref{cusps} into a unimodular
matrix and an upper triangular one of diagonal $b_j,j/b_j$.
The new argument has slope $b_j^2/j$ and the denominator in the
eta transformation is $(cz+d)b_j/j$ up to sign. The square roots
thus cancel the automorphy factor, leaving the asserted leading
power times a series in integral powers of the local variable
with nonzero constant term. Indeed, the divisibilities $j\mid N$ and $N\mid wc^2$ give
$j\mid wb_j^2$ by comparing prime exponents. In particular, the multiplier on
$\gamma T^w\gamma^{-1}$ is the exponential of $2\pi i$ times
\eqref{etaorder}.

For the level-six calculation use the notation
$[i,j,k,l]=\eta_1^i\eta_2^j\eta_3^k\eta_6^l$. We now introduce four
functions, with the letters $A,B,V$ local to this section
\[
 A=[-1,2,2,-1],\quad B=[2,-1,-1,2],\quad
 C=[-3,3,-3,3],\quad V=[2,-2,-2,2].
\]
The first two have weight one, and the last two have weight zero.
For $M=\sm{a}{b}{6c}{d}\in\Gam(6)$ define
\[
 \lambda(M)=a(b-c),\qquad
 \mu(M)=\chi_3(a)(-1)^{(a^2-1)/8}e^{2\pi i \lambda(M)/8},
 \qquad \nu(M)=e^{2\pi i \lambda(M)/6},
\]
where $\chi_3(a)$ is the sign congruent to $a$ modulo three.
We claim that the multipliers of $A,B,C,V$ are respectively
\begin{equation}\label{mu6}
                   \mu,\quad \mu^3,\quad\mu^4,\quad\nu .
\end{equation}

We first check that the proposed expressions have the required
multiplicativity on $\Gam(6)$.
On multiplying $M$ by a second matrix $M'=\sm{r}{s}{6t}{u}\in\Gam(6)$, we obtain
\[
 \begin{aligned}
 \lambda(MM')-\lambda(M)-\lambda(M')={}&(a^2-1)rs-(r^2-1)ac\\
                     &+6bt(2as-2cr+bu-dt).
 \end{aligned}
\]
The determinant equations make $a,r$ prime to six, so that
$a^2\equiv r^2\equiv1\pmod{24}$ and the formula proves multiplicativity
for $\nu$. For $\mu$ we need the last term modulo eight.
We claim that it is congruent to $6bt(ar+3bt)$. When $4\mid bt$ the two expressions
are already multiples of eight. If $bt$ is even but not divisible
by four, exactly one of $b,t$ is even and the two factors
$2as-2cr+bu-dt$ and $ar+3bt$ are both odd, giving the required congruence. When $b,t$ are odd, substitute $u\equiv r(1+6st)$ and
$d\equiv a(1+6bc)$ modulo four. The difference
$2as-2cr+bu-dt-ar-3bt$ then reduces modulo four to
\[
      (b-a)(r+t)+2s(a+brt)-2c(r+abt),
\]
whose three terms are all divisible by four.
The sign $(-1)^{(a^2-1)/8}$ is multiplicative on odd integers,
as one sees by writing $a^2r^2-1=r^2(a^2-1)+(r^2-1)$.
Replacing $ar$ by $ar+6bt$ in it contributes
$(-1)^{3bt(ar+3bt)/2}$, precisely the sign which cancels the
change in the exponential. The factor $\chi_3$ is unchanged by
adding $6bt$, completing the character verification.

To finish \eqref{mu6}, put $L_i=\sm{1}{0}{i}{1}$, and use the following
list of representatives for $\Gam(6)\backslash\SL$, numbered
from zero to eleven in the order written
\[
 I,\quad S,\ ST,\ ST^2,\ ST^{-3},\ ST^{-2},\ ST^{-1},\quad
 L_2,\ L_2T,\ L_2T^{-1},\quad L_3,\ L_3T^{-1}.
\]
The bottom rows give the twelve possible pairs of lines modulo two
and three. The generators we need are $-I$ and
$P_R=RT^{w_R}R^{-1}$ for $R=I,S,L_2,L_3$ with the widths below.
Indeed, right multiplication by $T$ moves through the four blocks,
contributing a left factor $P_R$ just when the exponent wraps around.
Writing $R_i$ for the representative of index $i$, right multiplication
by $S$ gives the following pairs and left factors
\[
\begin{array}{c|rrrrrr}
(i,j)&(0,1)&(2,6)&(3,9)&(4,10)&(5,7)&(8,11)\\ \hline
 R_i S R_j^{-1}& I&T^{-1}&T^{-1}&-I&-I&I
\end{array}
\]
The reverse directions follow from $S^2=-I$.
Following a word in $S,T$ and their inverses, beginning at $I$,
therefore produces only the listed generators on the left.
For a word in $\Gam(6)$ the final representative is again $I$.

The table gives the four exponents in \eqref{etaorder} multiplied
by $24$, followed by the values needed to evaluate $\mu,\nu$
\[
\begin{array}{c|r|rrrr|rr}
 R&w_R & A&B&C&V&\lambda(P_R)& a(P_R)\\ \hline
 I   &1&3&9&12&4&1&1\\
 S   &6&3&9&-12&4&1&1\\
 L_2 &3&9&3&12&-4&-25&-5\\
 L_3 &2&9&3&-12&-4&-25&-5
\end{array}
\]
Here $a(P_R)$ denotes the top left entry of $P_R$.
The values give \eqref{mu6} on the four parabolic generators.
On $-I$ the first two multipliers are both $-1$ and the others
are one, as required by their weights.

\subsection{Passing from six to forty-two}\label{extend42}
In addition to \eqref{form42} and \eqref{parameter42}, we shall need
one more eta quotient $v$ and its symmetric expression $j$
\begin{equation}\label{monster}
     v=\left(\frac{\eta_1\eta_6\eta_{14}\eta_{21}}
                      {\eta_2\eta_3\eta_7\eta_{42}}\right)^2,
                 \qquad j=v+2+v^{-1}.
\end{equation}
The products have the particularly useful factorizations
\[
 g_1=A(\tau)A(7\tau),\quad g_2=B(\tau)B(7\tau),\quad
 h=C(\tau)C(7\tau),\quad v=V(\tau)/V(7\tau).
\]
Given $M=\sm{a}{b}{6c}{d}\in\Gam(42)$, the divisibility $7\mid c$ allows
us to form the matrix $M_7=\sm{a}{7b}{6c/7}{d}\in\Gam(6)$.
The two exponents satisfy
$\lambda(M_7)\equiv-\lambda(M)\pmod8$ and $\lambda(M_7)\equiv \lambda(M)\pmod6$,
since $7$ is its own inverse in both residue rings.
The identities $\mu(M_7)=\mu(M)^{-1}$ and $\nu(M_7)=\nu(M)$ now
give cancellation of the multipliers in \eqref{mu6} for all four functions.
Consequently $g_1,g_2$ have weight two and trivial character at
level $42$, while $h$ and $v$ are invariant at that level.

We index the cusps by $l=\gcd(42,c)$, where $c$ is the cusp denominator.
Substituting the exponents in \eqref{etaorder} gives the following
orders in the corresponding local variables
\[
\begin{array}{c|rrrrrrrr}
 l&1&2&3&6&7&14&21&42\\ \hline
 g_1&1&3&3&1&1&3&3&1\\
 g_2&3&1&1&3&3&1&1&3\\
 h&-4&4&-4&4&-4&4&-4&4\\
 v&1&-1&-1&1&-1&1&1&-1
\end{array}
\]
In particular $g=g_1-g_2$ has order one at every cusp,
and $j$ has a simple pole there. The functions $h,v$ have
neither zeros nor poles on $\Hh$, by their convergent products.
Differentiating the invariance of $h$ shows that $J=Dh/h$ has
weight two. In any cusp expansion its transform is the logarithmic
derivative of the corresponding transform of $h$, so it is
holomorphic with constant term equal to the order of $h$ divided
by the cusp width.

\subsection{The three involutions}\label{w42}
For the three prime divisors of $42$, take the matrices
$W_p=\sm{pu}{b}{42}{p}$ in Section~\ref{obst}, with $pu-(42/p)b=1$. We record the action of these matrices on
all four functions
\begin{equation}\label{signs42}
\begin{array}{c|cc|cc|cc}
 p&u&b&g_1|W_p&g_2|W_p&h(W_p\tau)&v(W_p\tau)\\ \hline
 2&-10&-1&g_2&g_1&1/(64h)&1/v\\
 3&5&1&-g_2&-g_1&h&1/v\\
 7&1&1&g_1&g_2&h&1/v
\end{array}
\end{equation}
Here is a verification that includes the roots of unity.
For $M=\sm{a}{b}{c}{d}\in\SL$ with $c>0$, or with $c=0$
and $d=1$, we write the transformation law as
\[
       \eta(Mz)=e^{\pi i\rho(M)/12}\sqrt{cz+d}\,\eta(z).
\]
In the translation case the exponent $\rho(M)$ equals $b$.
Otherwise, taking $k=\lceil a/c\rceil$ and writing $M=T^k S M'$
gives the recursion
\begin{equation}\label{recur}
      M'=\mat{c}{d}{kc-a}{kd-b},\qquad
      \rho(M)=k-3+\rho(M').
\end{equation}
The new bottom left entry lies between zero and $c-1$, and when
it is zero the new bottom right entry is one.
The arguments of $M'z$ and its denominator add to the argument
of $cz+d$, since their product is $cz+d$ and both arguments
lie in $[0,\pi)$. Hence inversion contributes $e^{-\pi i/4}$
with no ambiguity of sign.

For a divisor $d$ of $42$ define $k_d=\gcd(p,d)$ and $d'=pd/k_d^2$,
so that $d'$ is obtained by inserting or removing $p$.
The effect of the involution on its argument is given by
$d(W_p\tau)=M_{p,d}(d'\tau)$, where
\[
 M_{p,d}=\mat{dpu/(k_d d')}{db/k_d}{42/(k_d d')}{p/k_d}
 \in\SL,\qquad
 \eta_d(W_p\tau)=e^{\pi i\rho(M_{p,d})/12}
          \sqrt{\frac{42\tau+p}{k_d}}\,\eta_{d'}(\tau).
\]
For reproducibility, the exponents from \eqref{recur} in the order
$\mathcal L$ are as follows
\[
\begin{array}{c|rrrrrrrr}
p\backslash d&1&2&3&6&7&14&21&42\\ \hline
2&-11&-22&-5&-10&-5&-10&-11&-22\\
3& -5& -1&-13&-5&1&5&5&13\\
7& -5& -1&1&5&-5&-1&1&5
\end{array}
\]
For example, the scalar products of the middle row with $r,s$
are $-12$ and $12$, giving the two minus signs in \eqref{signs42}.
The scalar products with the exponent vectors for $h$ and $v$
are respectively $(-96,72,48)$ and $(24,0,0)$ in row order,
so all six corresponding roots of unity equal one.
For either weight-two product the exponents over $p\mid d$ sum
to two, so the determinant factor in the slash action cancels
the denominator $p$ from the square roots.
For $h$ at $p=2$ that exponent sum is twelve, giving $2^{-6}$.
For the other two primes the analogous sum for $h$ is zero,
as are the corresponding sums for $v$ at all three primes.
Combining these observations with the permutation $d\mapsto d'$ proves \eqref{signs42}.

It follows that $j$ and $h^{-1}+64h$ are fixed by every $W_p$.
Logarithmic differentiation with the chain rule also gives
\begin{equation}\label{matching}
          g|W_p=-\ve_p g,\qquad J|W_p=-\ve_p J,\qquad
               (\ve_2,\ve_3,\ve_7)=(1,-1,-1).
\end{equation}
The determinant in the weight-two action is exactly the numerator
in the derivative of the fractional linear substitution.

\section{The quartic and the newform at level 42}\label{analytic42}

\subsection{An order bound at squarefree level}\label{order42}
Let $F$ be a nonzero holomorphic form of even weight $k>0$
and trivial character on $\Gam(N)$ with $N$ squarefree.
The sum of its orders over all cusps is at most
\begin{equation}\label{ordlimit}
                       \frac{k}{12}\prod_{p\mid N}(p+1).
\end{equation}
Indeed, multiplying the $I_N=\prod_{p\mid N}(p+1)$ transforms
$F|_k\gamma$ from Section~\ref{obst} gives a form $P_F$ on $\SL$
of weight $k I_N$ whose order at infinity is that sum.
A larger order would make $P_F^{12}/\Delta_0^{k I_N}$ invariant
and holomorphic with a zero at infinity, contrary to
Section~\ref{maximum}. If a form at level $42$ is carried to a
nonzero multiple of itself by each $W_p$, then its orders in all
eight cusp variables agree. This follows from the factorization
$W_D=\gamma_D\sm{D}{r}{0}{1}$ in Section~\ref{obst}, now using
the weight-$k$ determinant factor $(\det W_D)^{k/2}$.
In particular, at weight two such a form must vanish identically
if its expansion starts in degree at least three.

\subsection{Two identities for the same parameter}\label{calc42}
The two modular functions in Section~\ref{extend42} are related by
the polynomial $\Phi(X)=X^4-3X^3-5X^2+3X+20$. We shall prove the two
identities that determine the differential completely
\begin{equation}\label{tracepair}
             h^{-1}+64h=\Phi(j),\qquad J=(4j-1)g .
\end{equation}
The first is the level-$42$ trace formula in Raghava
\cite[Theorem~7.1 and Table~1]{Raghava}. The translation from his notation to ours is given by
$R_{\{2\}}^3=h^{-1}$, $R_{\{2,3,7\}}^2=v$ and $j_{42}=j$.
We give direct proofs of both identities, since the second one
identifies the differential attached to the specified newform.

Only the following initial terms of the products are needed
\begin{align*}
 v&=q^{-1}-2+q+O(q^4),&
 j&=q^{-1}+2q+2q^2+3q^3+O(q^4),\\
 h^{-1}&=q^{-4}-3q^{-3}+3q^{-2}-7q^{-1}+18+O(q),&
 J&=4+3q+3q^2+O(q^3),\\
 g_1&=q+q^2-q^4-2q^5-q^7+O(q^8),&
 g_2&=q^3-2q^4+q^6+O(q^8).
\end{align*}
For instance, through degree four the products $qv$ and $q^4/h$
are respectively
\[
 (1+q^3)^2\prod_{m=1}^4(1+q^m)^{-2}
 \quad\text{and}\quad
 (1+q^3)^{-3}\prod_{m=1}^4(1+q^m)^{-3}.
\]
The two expansions for $g_i$ follow by multiplying the theta
series of Section~\ref{parity42}. In the first product the positive
odd coordinates give exponents $(u^2+7v^2)/8$ and the other two
factors contribute $1-2q^3+O(q^8)$ through the required degree.

Substitution in $\Phi$ gives the displayed expansion of $h^{-1}$
through its constant term. The difference $h^{-1}+64h-\Phi(j)$
is holomorphic on $\Hh$ and tends to zero at infinity.
Invariance under the $W_p$ gives the same conclusion at every cusp,
so the maximum argument proves the first identity in \eqref{tracepair}.
For the second, $J-(4j-1)g$ is holomorphic even at the cusps,
since the simple zeros of $g$ cancel the simple poles of $j$.
It has the three signs in \eqref{matching}, and the expansions
give $(4j-1)g=4+3q+3q^2+O(q^3)$. The weight-two order bound
therefore proves the second identity. In particular $Z=j$, giving
an expression for \eqref{parameter42} that involves no division by $g$
and proves that its apparent poles inside $\Hh$ are removable.

To obtain the differential equation, factor the two translates
and the derivative of $\Phi$ as follows
\[
 \begin{aligned}
    \Phi(X)-16&=(X-4)(X-1)(X+1)^2,\\
    \Phi(X)+16&=(X-3)^2(X^2+3X+4),\\
    \Phi'(X)&=(X-3)(X+1)(4X-1).
 \end{aligned}
\]
On differentiating the first identity in \eqref{tracepair} we obtain
$\Phi'(j)Dj=(64h-h^{-1})J$. Squaring this equation and substituting $J=(4j-1)g$ from the
second identity gives
\[
      \Phi'(j)^2(Dj)^2=\big(\Phi(j)^2-256\big)(4j-1)^2g^2 .
\]
Cancelling the common factors gives precisely the differential equation \eqref{quartic42}.
This calculation is valid in Laurent series since $j$ has a pole
at infinity, so none of the cancelled factors is identically zero.

\subsection{The Euler factors at two, three and seven}\label{badrelation}
We have determined the signs of the involutions without assuming
any Hecke eigenvalue. To recover the $U_p$ relations we return to
the coset sum in Section~\ref{obst}. For $M=42/p$ the function
\[
 H_p=\sum_{\delta\in\Gam(42)\backslash\Gam(M)}(g|W_p)|\delta
     =g|W_p+U_p g=U_pg-\ve_p g
\]
is a cusp form on $\Gam(M)$. In fact every summand is a translate
of $-\ve_p g$ with positive fractional exponents at every cusp,
and invariance under $\Gam(M)$ gives integral exponents in its
local variables. The expansion
\[
                g=q+q^2-q^3+q^4-2q^5-q^6-q^7+O(q^8)
\]
shows that $[q]H_p=a(p)-\ve_p=0$ for all three primes.
At the prime two we also have $[q^2]H_2=a(4)-a(2)=0$.

At each of the three lower levels a nonzero $H_p$ would have order
at least one at each of the other three cusps. Adding these orders
to the one at infinity gives the contradictory bounds
\[
\begin{array}{c|r|cc}
 p&M&\text{lower bound on total order}&\text{upper bound from \eqref{ordlimit}}\\ \hline
 2&21&6&16/3\\
 3&14&5&4\\
 7&6&5&2
\end{array}
\]
Consequently all three traces vanish, proving $U_p g=\ve_p g$ at
every bad prime using coefficients only through $q^7$.

\subsection{All Hecke operators and the old space}\label{eig42}
We verify directly that the Hecke sums in Section~\ref{new} preserve
cusp forms of weight two here. Consider integral matrices of determinant
$n$ whose bottom left entry is divisible by $42$ and whose top left
entry is coprime to $42$. Left or right multiplication by $\Gam(42)$
preserves these conditions. Each left orbit has a unique representative
$\sm{u}{j}{0}{d}$ with $u,d>0$ and $0\le j<d$.
Indeed one reduces the first column $(a,c)^{\rm t}$ by the Euclidean
algorithm, taking bottom row $(-c/u,a/u)$ for $u=\gcd(a,c)$.
Since $u$ is coprime to $42$, this operation is in $\Gam(42)$,
and translations finish the reduction. The first column gcd is
unchanged on the left, so a matrix relating two such representatives
fixes $(1,0)^{\rm t}$ and must be a translation.
These are precisely the matrices in the Hecke sum, so right
multiplication permutes its terms up to left equivalence.
At every cusp a further first-column reduction in $\SL$ writes each
matrix times the cusp representative as a unimodular matrix times an
upper triangular matrix with positive diagonal.
Thus only positive rational exponents occur, and periodicity gives
cuspidality in the local variable.

The space of cusp forms with the three $U_p$ eigenvalues in Section~\ref{badrelation} has
dimension one. Otherwise a nonzero linear combination $G$ would have
zero coefficient at $q$, and $U_2G=G$ would also kill its coefficient
at $q^2$. The proof of \eqref{atkin} uses only cuspidality and the
bad-prime relations, so each $W_p$ still acts on $G$ by a sign.
The argument with $W_D$ therefore gives order at least three at
each of the eight cusps. The sum would be at least twenty-four, exceeding the upper bound
of sixteen from \eqref{ordlimit}.

For $(n,42)=1$, the operator $\mathcal T_n$ commutes with all three
$U_p$ by the coefficient formula, since $u\mid(m,n)$ is equivalent
to $u\mid(pm,n)$ when $p\mid42$.
Thus $\mathcal T_n g$ belongs to the same one-dimensional space,
and comparing first coefficients gives $\mathcal T_n g=a(n)g$.
The same formula shows that for $n=n_0\prod_{p\mid42}p^{e_p}$
with $(n_0,42)=1$, the operator is
$\mathcal T_{n_0}\prod_{p\mid42}U_p^{e_p}$.
This proves the normalized eigenform assertion at all indices.

For completeness we verify orthogonality to the old space directly.
For weight two the inner product at a given level is the integral
of $G(z)\overline{H(z)}\,\dd x\,\dd y$, $z=x+iy$, over a fundamental
region. The translates used in Section~\ref{maximum} form such a
region up to boundaries of area zero. Indeed in the interior of
$\mathcal D$, one has $|cz+d|>1$ for every coprime bottom row with
$c\ne0$, by $y>\sqrt3/2$ for $|c|\ge2$ and the defining inequalities
for $|c|=1$. Applying this to a matrix and its inverse leaves only
translations as possible identifications of interior points, and the
open strip excludes all nontrivial translations.
Cusp decay gives absolute convergence, and the area change
$(\det M)^2/|cz+d|^4$ is exactly the product of the two slash factors
with the second conjugated. Thus changing a region by a group element,
or cutting it into pieces and translating the pieces to another
fundamental region, preserves the integral.

For $p\mid42$ and $M=42/p$, let $H$ be a cusp form at level $M$.
Averaging $g$ over the cosets in the proof of \eqref{atkin} gives
zero, because there the sum of translates of $g|W_p=-\ve_p g$
vanishes. Splitting the level-$42$ integral over the corresponding
translates of a level-$M$ region now gives $\langle g,H\rangle=0$.
The matrix $W_p$ normalizes $\Gam(42)$ and hence preserves the
inner product by the same area calculation. Since $H|W_p=pH(pz)$, this also gives the second orthogonality relation
$\langle g,H(p\,\cdot)\rangle=0$.
These forms span the old space, since in any $H_0(dz)$ from
a proper level $L$ with $Ld\mid42$, one can take $p\mid42/L$ and
remove a factor $p$ from $d$ if present.
The remaining rescaling has level dividing $M$, as follows by
conjugating the group by the diagonal matrix and using the same
upper triangular cusp reduction as above. Thus $g$ is orthogonal to the entire old space.

Finally, extracting the coefficient of $q^m$ from $\mathcal T_n g=a(n)g$ gives
\[
  a(m)a(n)=\sum_{\substack{u\mid(m,n)\\(u,42)=1}}u\,a(mn/u^2).
\]
This gives multiplicativity and the prime-power recurrence at every
good prime, while the three $U_p$ relations give the geometric series
at the bad primes.
By Section~\ref{parity42} and the local calculations in Section~\ref{pilot},
these are the Euler factors of both curves in Theorem~\ref{fortytwo}.
For absolute convergence in $\Re s>2$, integrate the Fourier expansion
at height $1/n$ against $e^{-2\pi inx}$ over $0\le x\le1$. The bound on $y|g(z)|$ in
Proposition~\ref{split} gives $|a(n)|=O(n)$ and justifies multiplication
of the local series in that half-plane.

\subsection{The maps behind the two character sums}
The change of variable used over finite fields also yields explicit
modular parametrizations of both curves. For the first map define
two functions of $\tau$ by
\[
       w=8\left(1-\frac{3}{Z-1}\right),\qquad
       Y=\frac{Dw}{g}=\frac{24\,DZ}{(Z-1)^2g}.
\]
By \eqref{quartic42} these satisfy the first equation of
\eqref{secondcurve}. In the integral coordinates of the second
equation the differential is normalized by
\[
         \frac{Dx_0}{2y_0+x_0+1}=\frac{Dw}{Y}=g .
\]
At the cusp at infinity we have $w=8-24q+O(q^2)$ and $Y=-24+O(q)$.
The further substitution
\[
   x=w-32+\frac{256}{w},\qquad
   y=\left(1-\frac{256}{w^2}\right)Y
\]
gives $y^2=x(x+1)(x+64)$ and $Dx/y=g$ by direct calculation.
In each case the functions are invariant and meromorphic, and the
cubic equation extends the map across poles as in Section~\ref{map}.
The quadratic equation for $w$ over a given $x$ is precisely the
one counted in \eqref{twocubic}.

\subsection{An independent check of the differential}\label{longcheck}
Our original calculation of \eqref{quartic42} used no formula for
$j$, so it provides a check on the subsequent identification with
the trace polynomial. Introducing the alternating expression $K=gDJ-JDg$ gives the derivative $DZ=K/(4g^2)$.
On differentiating the two weight-two laws, the terms from the
derivative of the automorphy factor cancel. Thus $K$ has weight six,
and after any cusp substitution the same expression in the transformed
forms proves holomorphy. After denominators have been cleared, the proposed differential
equation becomes
\begin{equation}\label{cleared}
    16K^2=g^2(J-15g)(J-3g)(J^2+14Jg+77g^2).
\end{equation}
The two sides have weight twelve, so \eqref{ordlimit} reduces their
equality to agreement through $q^{96}$.
The \TeX{} source includes an optional integer check of these
coefficients, of the multipliers on generators obtained from all
$96$ cosets, and of the relations $a(pn)=\ve_p a(n)$ through
$n=16$ for $p=2,3,7$. The proof above uses neither the program nor
any tabulated coefficients of an elliptic curve.

\subsection{Scope of the argument}
The example shows that the obstruction to a single eta quotient
still leaves room for an elementary proof with a short linear
combination. Here the three bad-prime relations isolate one line, while the
matching signs of $J$ and $g$ allow their quotient to be identified
from its first few terms.
One can see where the proof ceases to be uniform by repeating the
order estimate at an arbitrary even squarefree level $N$. The relation
at two still forces a form with vanishing first coefficient to have
order at least three at every cusp. For this lower bound to exceed
the upper bound on total order one needs
\[
    3\cdot 2^{\omega(N)}>\frac16\prod_{p\mid N}(p+1),
    \qquad\text{or equivalently}\qquad
    \prod_{p\mid N}\frac{p+1}{2}<18 .
\]
At level $42$ the product is twelve, but the inequality fails for
all sufficiently large squarefree $N$, since each factor exceeds one
and the largest prime divisor grows without bound.
Extending this proof to the Frey family would require another way
of identifying the eigenform, as well as a uniform construction of
the differential.

\section*{Acknowledgment}
The author used OpenAI's ChatGPT to develop the argument, search the
literature, check the calculations, and prepare the manuscript.

\end{document}